\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=2.7cm]{geometry}
\usepackage{amssymb,mathtools,microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black]{hyperref}
\hypersetup{pdfauthor={Ren Hu and Hua Liu},
  pdftitle={Height and boundary decay for Q-spaces on bounded symmetric domains}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{\mathbb D}
\newcommand{\B}{\mathbb B}
\newcommand{\Hol}{\mathcal O}
\newcommand{\Pol}{\mathcal P}
\newcommand{\Qsp}{Q_{\nu,m}}
\newcommand{\one}{\boldsymbol{1}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Eng}{Engli\v{s}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\title[Height and boundary decay for $Q$-spaces]{Height and boundary decay for $Q$-spaces\\
  on bounded symmetric domains}

\author[Ren Hu]{Ren Hu}
\address[Ren Hu]{School of Computing and Information Technology,
  Great Bay University, University Road No. 16, Dongguan 523000, China}
\address[Ren Hu]{Tsinghua Shenzhen International Graduate School,
  Tsinghua University, Xili University Town, Nanshan District,
  Shenzhen 518055, Guangdong, China}
\email{\href{mailto:renhu@gbu.edu.cn}{renhu@gbu.edu.cn}}

\author[Hua Liu]{Hua Liu}
\address[Hua Liu]{Department of Mathematics,
  Tianjin University of Technology \& Education, Tianjin 300222, P. R. China}
\email{\href{mailto:daliuhua@163.com}{daliuhua@163.com}}
\thanks{Hua Liu is the corresponding author.}

\date{1 January 2027}

\begin{document}

\begin{abstract}
Arazy and \Eng{} defined weighted $Q$-spaces on irreducible bounded symmetric domains by selecting a polynomial component of a translated holomorphic function. We prove that the height of the component in the composition series determines both the space, up to equivalence of seminorms, and the exact boundary decay exponent of its diagonal kernel. On every such domain the exponent vanishes below maximal height. It vanishes at every height if the rank does not divide the complex dimension. On a tube type domain the only remaining case has exponent equal to the genus. We obtain these conclusions by averaging over the compact stabilizer and examining the last part of the signature. We also prove that the mixed kernels are symmetric polynomials in the squared spectral values. Their degree bounds give a finite expansion, and the multiplicity of a boundary factor gives the exact diagonal exponent. A formal verification of the main results in Lean is also provided.
\end{abstract}

\maketitle

\section{Introduction}

To measure the oscillation of a holomorphic function on the disc, one can move a point to the origin and take a Taylor coefficient. On an irreducible bounded symmetric domain of higher rank, a homogeneous Taylor term generally splits into several irreducible components under the stabilizer of the origin. Choosing a component therefore requires more information than specifying a degree. How much of this information survives integration and passage to the supremum over all automorphisms?

Ouyang, Yang and Zhao \cite{OYZ} studied invariant $Q$-spaces on the ball using the invariant gradient and the Green function. Arazy and \Eng{} \cite{AE} associated a space $Q_{\nu,m}$ with each real weight parameter $\nu$ and each signature $m$ indexing a polynomial component. For $\nu>p-1$, where $p$ is the genus, their comparison theorem \cite[Corollary~15]{AE} gives equivalent seminorms for signatures of equal height in the composition series. The difficulty in extending this result to smaller $\nu$ is that the weight itself can have infinite mass.

There is a related pointwise question. Write $K_m$ for the diagonal of the reproducing kernel of the component and $\Delta_m$ for its invariant differential operator. Let $h$ denote the generic norm on the diagonal. Arazy and \Eng{} \cite[Theorem~19]{AE} characterized the weights for which $Q_{\nu,m}$ is nontrivial in terms of the largest exponent $\rho_m$ for which $\Delta_m K_m\le C h^{\rho_m}$ throughout the domain. The converse inference can fail. All exponents strictly greater than $p-1$ give the same nontriviality interval $[0,\infty)$. The nontriviality criterion alone cannot distinguish the exponents in this range.

Our comparison argument uses the compact stabilizer twice. A single average isolates a prescribed component and yields an integral inequality for every real weight. Averaging at both ends of a matrix coefficient transfers each admissible pointwise decay estimate between signatures of equal height. A pointwise comparison of the two kernels themselves can fail even on the disc.

This second comparison makes the last part of a signature decisive. If setting it to zero preserves the height, the new kernel stays bounded below along a spectral ray. The original exponent must then vanish. A contribution from the last part forces maximal height and requires the rank to divide the complex dimension. For tube type domains, a power of the Jordan determinant settles the remaining case. Two matrix balls show how the answer at maximal height can change when the domain is not of tube type.

Section~\ref{sec:prelim} fixes the normalizations and records the coupling criterion from the composition series. Section~\ref{sec:comparison} proves the comparison theorem, and Section~\ref{sec:rankone} treats the ball and the disc. Section~\ref{sec:polynomial} uses the joint Peirce decomposition to eliminate the square roots in the mixed kernels and to identify the decay exponent with a polynomial multiplicity. Section~\ref{sec:tube} gives the vanishing criterion, the tube type classification and the two matrix examples.

\section{Preliminaries}\label{sec:prelim}

\subsection{Geometry and invariant measure}

Let $\Omega\subset Z\simeq\C^d$ be an irreducible bounded symmetric domain of positive complex dimension in its Harish-Chandra realization. Thus $\Omega$ is bounded, convex and circular about the origin. Write $G=\Aut(\Omega)$ and $K=\{g\in G:g0=0\}$. Fix a $K$-invariant Hermitian inner product on $Z$. We take the standard Euclidean inner product on the ball and the disc and the Hilbert--Schmidt inner product in matrix coordinates. We use the conventions of \cite[Section~2]{AE} for the Hermitian Jordan triple product $\{z,x,w\}$, linear in the outside variables and conjugate linear in the middle variable. Background on the realization and the polynomial decomposition can also be found in \cite{FK,CalSurvey}.

Let $r$ be the rank, $a,b$ the characteristic multiplicities, and $p$ the genus. A domain is of tube type if it is biholomorphic to a tube over an open convex cone containing no affine line. In the bounded realization this is equivalent to $b=0$ \cite[Section~2]{AE}. We have
\begin{equation}\label{eq:parameters}
 d=r+\tfrac12 r(r-1)a+rb,\qquad p=2+(r-1)a+b .
\end{equation}
Fix a Jordan frame $e_1,\ldots,e_r$ and write $D(z,x)w=\{z,x,w\}$ and $D_j=D(e_j,e_j)$. The joint Peirce spaces give the orthogonal decomposition
\[
 Z=\bigoplus_{0\le i\le l\le r} Z_{il},\qquad
 D_j|_{Z_{il}}=\tfrac12(\delta_{ji}+\delta_{jl})I,\qquad Z_{00}=0 .
\]
In particular $\exp(i\theta D_j)\in K$ for real $\theta$, since $iD_j$ is a triple derivation. Every point of $\Omega$ is a $K$-translate of $x=\sum_{j=1}^r t_je_j$ with $0\le t_j<1$. The generic norm $h(z,w)$ is a sesquiholomorphic polynomial normalized by $h(z,0)=1$. For such an $x$, the diagonal $h(x)=h(x,x)$ and the positive square root of the Bergman operator are given by
\begin{equation}\label{eq:peirce}
 h(x)=\prod_{j=1}^r(1-t_j^2),\qquad
 B(x,x)^{1/2}|_{Z_{il}}=\sqrt{1-t_i^2}\sqrt{1-t_l^2}\,I ,
 \qquad t_0=0 .
\end{equation}
Both identities hold also for signed real $t_j$ with $|t_j|<1$. We use the involution $\phi_x$ interchanging $0$ and $x$,
\begin{equation}\label{eq:phi}
 \phi_x(z)=x-B(x,x)^{1/2}(I-D(z,x))^{-1}z .
\end{equation}
For any $x$ and any $g$ with $g0=x$, we have $g=\phi_x k$ for some $k\in K$.

The invariant measure is $d\mu(z)=h(z)^{-p}\,dz$, where $dz$ denotes a fixed Lebesgue measure on $Z$. For a nonnegative measurable $K$-invariant function $F$, polar integration gives
\begin{equation}\label{eq:polar}
 \int_\Omega F(z)\,d\mu(z)
 =c_\Omega\int_{[0,1)^r} F\Big(\sum_j t_j e_j\Big)
 \prod_j\frac{t_j^{2b+1}}{(1-t_j^2)^p}
 \prod_{i<j}|t_i^2-t_j^2|^a\,dt .
\end{equation}
The positive constant $c_\Omega$ accounts for the normalization of $dz$ and the permutations of the spectral coordinates. In particular, $\int_\Omega h^\eta\,d\mu<\infty$ exactly when $\eta>p-1$. For necessity one can let one variable tend to $1$ while the others range over disjoint compact intervals in $(0,1)$.

\subsection{Signatures and the composition series}

For a signature $m=(m_1,\ldots,m_r)$ with integers $m_1\ge\cdots\ge m_r\ge0$, set $|m|=\sum_j m_j$. Equip the holomorphic polynomials with the Fischer inner product, linear in the first variable, for which $\ip{z^\alpha}{z^\beta}_F=\delta_{\alpha\beta}\alpha!$ in orthonormal coordinates. The polynomial algebra decomposes without multiplicities as the algebraic direct sum of pairwise inequivalent irreducible unitary $K$-modules $\Pol_m$ \cite[Theorem~2.1]{FK}. Every element of $\Pol_m$ is homogeneous of degree $|m|$. We write $d_m=\dim\Pol_m$ and let $P_m f$ be the orthogonal projection of the degree $|m|$ Taylor term of $f$ onto $\Pol_m$. Thus $P_m$ is a continuous map from $\Hol(\Omega)$, with the topology of uniform convergence on compact sets, to $\Pol_m$.

The group acts by $\pi(g)f=f\circ g^{-1}$. For $k\ge0$, put $(c)_k=\prod_{i=0}^{k-1}(c+i)$, with $(c)_0=1$. We use the height
\begin{equation}\label{eq:height}
 \begin{split}
 q(m)&=\ord_{\lambda=0}
       \prod_{j=1}^r\big(\lambda-\tfrac a2(j-1)\big)_{m_j}\\
 &=\#\{j:\ \tfrac a2(j-1)\in\Z_{\ge0},\
                  m_j>\tfrac a2(j-1)\}.
 \end{split}
\end{equation}
Call $j$ eligible if $a(j-1)/2$ is an integer. The index $j=1$ contributes whenever $m\ne0$. All eligible indices contribute when $m_r$ is sufficiently large, so the maximum height $q=\max_m q(m)$ is the number of eligible indices. Put
\[
 \mathcal M_i=\{f\in\Hol(\Omega): P_m f=0\ \text{if }q(m)>i\},
 \qquad -1\le i\le q.
\]
Thus $\mathcal M_{-1}=0$, $\mathcal M_0=\C$ and $\mathcal M_q=\Hol(\Omega)$.

We use the closed-subspace form of the composition series theorem. The closed $G$-invariant linear subspaces of $\Hol(\Omega)$ are exactly the $\mathcal M_i$. See \cite[Theorem~5.3]{FK} for the polynomial modules and \cite[Propositions~3.1 and 3.4]{CalSurvey} for the closed-subspace formulation at parameter zero. The latter also follows from the bounded realization in \cite[Proposition~4.7 of the preprint]{CalSiegel}. We apply this result only to closed subspaces in the compact-open topology.

\begin{lemma}\label{lem:coupling}
For two signatures $m,n$ one has
\[
 P_m\pi(u)|_{\Pol_n}\ne0\text{ for some }u\in G
 \quad\Longleftrightarrow\quad q(m)\le q(n).
\]
\end{lemma}
\begin{proof}
The closed linear span of all $\pi(g)\Pol_n$ is contained in $\mathcal M_{q(n)}$ and contains $\Pol_n$. By the composition series theorem it equals $\mathcal M_{q(n)}$, since $\Pol_n$ is not contained in $\mathcal M_{q(n)-1}$. The continuous projection $P_m$ is nonzero on this closed span precisely when $q(m)\le q(n)$. In that case it must be nonzero on at least one of the translates.
\end{proof}

\subsection{Invariant energies}

For any Fischer orthonormal basis $(v_j)_{j=1}^{d_m}$ of $\Pol_m$, write
\[
 K_m(z,w)=\sum_j v_j(z)\overline{v_j(w)},\qquad K_m(z)=K_m(z,z).
\]
Let $\Delta_m$ denote the invariant differential operator of \cite[Sections~3 and 4]{AE} associated with this kernel. We recall a description that fixes all constants. If $v(z)=\sum_\alpha v_\alpha z^\alpha$, put $v^*(\partial)=\sum_\alpha\overline{v_\alpha}
\partial_z^\alpha$. For a smooth function $U$,
\[
 (\Delta_m U)(x)=
 \sum_j\left[
 v_j^*(\partial)\overline{v_j^*(\partial)}(U\circ\phi_x)
 \right]_{z=0},
\]
where the conjugate operator differentiates in $\bar z$. The contraction is unchanged by a unitary change of basis. Since $K$ acts linearly and unitarily on $\Pol_m$, the same formula holds with $\phi_x$ replaced by any automorphism sending $0$ to $x$. In particular, for every smooth, possibly complex-valued $U$ and every $g\in G$,
\[
 \Delta_m(U\circ g)=(\Delta_m U)\circ g .
\]
This description agrees with the kernel convention of \cite[Lemma~10 and the proof of Proposition~11]{AE}. In particular
\begin{equation}\label{eq:energy}
 E_m(f)(x):=(\Delta_m|f|^2)(x)
 =\|P_m(f\circ\phi_x)\|_F^2,\qquad f\in\Hol(\Omega).
\end{equation}
Indeed, $v_j^*(\partial)$ applied to $f\circ\phi_x$ at zero gives its Fischer coefficient along $v_j$. Covariance gives $E_m(\pi(g)f)(x)=E_m(f)(g^{-1}x)$. For the zero signature, $\Delta_0$ is the identity and $E_0(f)=|f|^2$.

For $\nu\in\R$ define
\begin{equation}\label{eq:qnorm}
 [f]_{\nu,m}^2=\sup_{\phi\in G}
 \int_\Omega E_m(f\circ\phi)(z)h(z)^\nu\,d\mu(z),\qquad
 \Qsp=\{f\in\Hol(\Omega):[f]_{\nu,m}<\infty\}.
\end{equation}
The supremum may be infinite on $\Hol(\Omega)$. On its finite domain $\Qsp$, the square root is a seminorm by the $L^2$ triangle inequality applied to the vector of Fischer coefficients in \eqref{eq:energy}. Its kernel is $\mathcal M_{q(m)-1}$. Indeed, by continuity and positivity, vanishing of the seminorm is equivalent to $P_m\pi(g)f=0$ for all $g$. The common kernel is a closed invariant subspace containing $\mathcal M_{q(m)-1}$, and its intersection with $\Pol_m$ is zero. The composition series therefore determines it. As in \cite{AE}, we call $\Qsp$ \emph{nontrivial} if it strictly contains this kernel.

Define the mixed kernels by
\begin{equation}\label{eq:mixed}
 A_{mn}(x)=\Delta_m K_n(x)=\sum_{j=1}^{d_n} E_m(w_j)(x),
 \qquad A_m=A_{mm},
\end{equation}
where $(w_j)$ is a Fischer orthonormal basis of $\Pol_n$. These functions are $K$-invariant, nonnegative and real analytic on $\Omega$. Indeed, the positive square root of $B(x,x)$ depends real analytically on $x$ in the domain, and only a finite jet of \eqref{eq:phi} at zero is needed. Boundedness follows by applying Cauchy estimates at the origin to the uniformly bounded family $w_j\circ\phi_x$. At the origin $\phi_0=-I$, so $A_{mn}(0)=\delta_{mn}d_n$.

For clarity about normalization, suppose we multiply the Hermitian norm on $Z$ by $\lambda>0$ while keeping $dz$ fixed. The Fischer norm in degree $j$ is then multiplied by $\lambda^{-j}$, as one sees by rescaling the orthonormal coordinates. Thus $K_n$ is multiplied by $\lambda^{2|n|}$ and $\Delta_m$ by $\lambda^{-2|m|}$. Hence $A_{mn}$ acquires the factor $\lambda^{2(|n|-|m|)}$, which is one on the diagonal. Replacing $dz$ by $c\,dz$ for $c>0$ multiplies every squared seminorm in \eqref{eq:qnorm} by $c$.

We will compare the sets of admissible exponents
\begin{equation}\label{eq:decay}
 \mathcal R_m=\{\beta\ge0:\ \sup_{x\in\Omega} A_m(x)h(x)^{-\beta}<\infty\},
 \qquad \rho_m=\sup\mathcal R_m .
\end{equation}

The set in \eqref{eq:decay} records whether the estimate holds at the critical exponent.

\section{Comparison by compact averaging}\label{sec:comparison}

Our first result compares the integral seminorms and the pointwise decay exponents. The first assertion uses one translation between polynomial components. The second requires translations in both directions.

\begin{theorem}\label{thm:comparison}
Let $\Omega$ be an irreducible bounded symmetric domain and let $m,n$ be signatures.
\begin{enumerate}
\item If $q(m)\le q(n)$, then $Q_{\nu,m}\subseteq Q_{\nu,n}$ for every $\nu\in\R$, and there is a constant $C=C(\Omega,m,n,\nu)>0$ such that
\[
 [f]_{\nu,n}\le C[f]_{\nu,m}\qquad(f\in Q_{\nu,m}).
\]
In particular, $q(m)=q(n)$ implies $Q_{\nu,m}=Q_{\nu,n}$ with equivalent seminorms.
\item If $q(m)=q(n)$, then $\mathcal R_m=\mathcal R_n$. In particular, $\rho_m=\rho_n$.
\end{enumerate}
\end{theorem}

We first record the two estimates used in the proof. Haar measure $dk$ on $K$ has total mass one.

\begin{lemma}\label{lem:schur}
Let $V$ be a finite-dimensional complex Hilbert space and $L:\Hol(\Omega)\to V$ a continuous linear map. Then for each signature $n$ and each $f\in\Hol(\Omega)$,
\begin{equation}\label{eq:schur}
 \int_K\|L\pi(k)f\|_V^2\,dk
 \ \ge\ \frac{\|L|_{\Pol_n}\|_{\HS}^2}{d_n}\,\|P_n f\|_F^2 .
\end{equation}
\end{lemma}
\begin{proof}
For a polynomial $f$, polarize the integral on the left. The resulting form is $K$-invariant. Schur's lemma eliminates the terms between inequivalent components, and the restriction to $\Pol_j$ is a scalar multiple of its Fischer inner product. Taking the trace on that component gives the scalar $\|L|_{\Pol_j}\|_{\HS}^2/d_j$. Retaining the $n$ term gives \eqref{eq:schur}.

For a general $f$, the Taylor series grouped by homogeneous degree converges uniformly on compact subsets because $\Omega$ is circular and convex. If $C$ is compact in $\Omega$, so is $KC$. Consequently the convergence after composition with $k^{-1}$ is uniform on $C$ and uniform in $k\in K$. By continuity of $L$, the images of these translates converge uniformly in $V$. The projection $P_n$ is unchanged by truncation at any degree at least $|n|$, so passing to the limit proves the estimate.
\end{proof}

Set $H(g)=h(g^{-1}0)$ for $g\in G$. If $g=\phi_x k$, then $g^{-1}0=k^{-1}x$, so $H(g)=h(g0)=H(g^{-1})$.

\begin{lemma}\label{lem:weight}
For compact subsets $C_1,C_2$ of $G$ there is a constant $c\ge1$ such that
\[
 c^{-1}H(g)\le H(ugv)\le cH(g)
 \qquad (g\in G,\ u\in C_1,\ v\in C_2).
\]
\end{lemma}
\begin{proof}
For the measure $dz$ the Bergman kernel is $\operatorname{vol}(\Omega)^{-1}h(z,w)^{-p}$ \cite{FK}. Invariance of the absolute value of the normalized kernel under $\phi_x$ gives
\begin{equation}\label{eq:generic-transform}
 h(\phi_x y)=\frac{h(x)h(y)}{|h(y,x)|^2}.
\end{equation}
The polynomial $h(y,x)$ is bounded on $\overline\Omega\times \overline\Omega$. When $u=\phi_x k$ varies in a compact set, $h(x)$ has a positive lower bound, so $h(uy)\ge c_0 h(y)$ uniformly in $y$. Apply this estimate to $u^{-1}$ at $uy$ to get the reverse bound. Use $H(g)=h(g0)$ for left translations and $H(g)=h(g^{-1}0)$ for right translations.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:comparison}]
Write
\[
 M_{ij}(g)=P_i\pi(g)|_{\Pol_j},\qquad
 \mathcal E_i(g,f)=\|P_i\pi(g)f\|_F^2=E_i(f)(g^{-1}0).
\]
The Fischer norms here are taken on individual polynomial components. We use $\pi(g)$ on $\Hol(\Omega)$ with its compact-open topology.

\emph{Comparison of the seminorms.} For $q(m)\le q(n)$, choose $u\in G$ by Lemma~\ref{lem:coupling} with $c_1=\|M_{mn}(u)\|_{\HS}^2/d_n>0$. Apply Lemma~\ref{lem:schur} to $L=P_m\pi(u)$ with input $\pi(g)f$. This gives
\begin{equation}\label{eq:first}
 c_1\mathcal E_n(g,f)\le\int_K\mathcal E_m(ukg,f)\,dk .
\end{equation}
Normalize Haar measure on $G$ by
\[
 \int_G F(g)\,dg
 =\int_\Omega\int_K F(k\phi_x)\,dk\,d\mu(x)
 \qquad(F\ge0\ \text{measurable}).
\]
Indeed, $(k,x)\mapsto k\phi_x$ is a homeomorphism of $K\times\Omega$ onto $G$, with inverse $g\mapsto(g\phi_{g^{-1}0},g^{-1}0)$. In particular the displayed measure is locally finite, with pushforward $d\mu$ under $g\mapsto g^{-1}0$. Right multiplication by $v$ replaces $x$ by $v^{-1}x$ and $k$ by $k(\phi_x v\phi_{v^{-1}x})$, where the factor in parentheses fixes the origin. Thus the displayed measure is right invariant. It is also invariant under inversion, since $(k\phi_x)^{-1}=k^{-1}\phi_{kx}$ and $d\mu$ is $K$-invariant. In particular, left translation preserves $dg$.

Multiply \eqref{eq:first} by $H(g)^\nu$ and integrate over $G$. By Tonelli's theorem we may integrate first in $g$ on the right. With $g'=ukg$, the measure is unchanged, and Lemma~\ref{lem:weight} gives $H(g)^\nu\le C_\nu H(g')^\nu$ uniformly in $k$. The two-sided estimate in the lemma allows either sign of $\nu$. We obtain
\begin{equation}\label{eq:integral}
 \int_\Omega E_n(f)(x)h(x)^\nu\,d\mu(x)
 \le C'\int_\Omega E_m(f)(x)h(x)^\nu\,d\mu(x).
\end{equation}
All integrals in this argument are nonnegative and may take the value $+\infty$. The constant in \eqref{eq:integral} is independent of $f$. Replace $f$ by $f\circ\phi$ and take the supremum over $\phi\in G$. When the heights agree, reverse the roles of $m$ and $n$.

\emph{Comparison of the decay exponents.} Suppose $q(m)=q(n)$. Keep $u$ as above and choose $v\in G$ such that $c_2=\|M_{nm}(v)\|_{\HS}^2/d_n>0$. Write
\[
 F_i(g)=\|M_{ii}(g)\|_{\HS}^2=A_i(g^{-1}0).
\]
We claim that
\begin{equation}\label{eq:double}
 c_1c_2 F_n(g)\le
 \int_K\int_K F_m(ukg\ell v)\,dk\,d\ell .
\end{equation}
Indeed, let $(w_j)_{j=1}^{d_m}$ be an orthonormal basis of $\Pol_m$. By \eqref{eq:first},
\[
 \int_K\|P_m\pi(ukg\ell v)w_j\|_F^2\,dk
 \ge c_1\|P_n\pi(g\ell v)w_j\|_F^2 .
\]
For the remaining average use Lemma~\ref{lem:schur} with $L=P_n\pi(g)$ and input $\pi(v)w_j$. It yields
\[
 \int_K\|P_n\pi(g\ell v)w_j\|_F^2\,d\ell
 \ge \frac{F_n(g)}{d_n}\,\|P_n\pi(v)w_j\|_F^2 .
\]
Summing over $j$ proves \eqref{eq:double}. The factor $F_n(g)$ comes from the restriction of the second map $L$ to $\Pol_n$, which explains the occurrence of $d_n$ in both denominators.

If $\beta\in\mathcal R_m$, the integrand in \eqref{eq:double} is bounded by $C H(ukg\ell v)^\beta$. Since $uK$ and $Kv$ are compact, Lemma~\ref{lem:weight} bounds this by $C' H(g)^\beta$. Thus $\beta\in\mathcal R_n$. Interchanging $m,n$ proves equality of the two sets.
\end{proof}

\begin{corollary}\label{cor:local}
Let $B(x,R)$ denote the ball of radius $R$ about $x$ for the Bergman distance. If $q(m)\le q(n)$, then for every $R>0$ there is a constant $C_R$, independent of $f$ and $x$, such that
\[
 E_n(f)(x)\le C_R\int_{B(x,R)} E_m(f)(y)\,d\mu(y)
 \qquad(f\in\Hol(\Omega)).
\]
\end{corollary}
\begin{proof}
This is a local version of the estimate in the proof of \cite[Theorem~14]{AE}. For $U=B(0,R)$ integrate \eqref{eq:schur} with $L=P_m\pi(\phi_w)$ over $w\in U$. Invariance of $U$ and $d\mu$ under $K$ gives
\[
 \int_U E_m(f)(w)\,d\mu(w)
 \ge \frac{\|P_n f\|_F^2}{d_n}\int_U A_{mn}(w)\,d\mu(w).
\]
The last integral is finite since $U$ is relatively compact. It is positive by Lemma~\ref{lem:coupling} and real analyticity of $A_{mn}$. Indeed, a nonzero map $M_{mn}(u)$ gives $A_{mn}(u^{-1}0)=\|M_{mn}(u)\|_{\HS}^2>0$. If the integral vanished, continuity and nonnegativity would force $A_{mn}$ to vanish on $U$, hence on the connected domain $\Omega$ by real analyticity. Since $E_n(f)(0)=\|P_n f\|_F^2$, replacing $f$ by $f\circ\phi_x$ proves the assertion.
\end{proof}

\begin{remark}
Even at equal height the functions $A_m$ need not be pointwise comparable. On the disc, $\phi_t(z)=(t-z)/(1-tz)$ for real $0\le t<1$. The coefficient of $z^k$ in $\phi_t(z)^k$ gives the scalar action of $P_k\pi(\phi_t)$ on $\Pol_k$. For $k=1,2$ this gives
\[
 A_1(t)=(1-t^2)^2,\qquad A_2(t)=(1-t^2)^2(1-3t^2)^2 .
\]
The zero at $t=1/\sqrt{3}$ prevents a pointwise bound of $A_1$ by a constant times $A_2$. The averaged bound \eqref{eq:double} retains the boundary information.
\end{remark}

\section{Nontriviality and the rank-one domains}\label{sec:rankone}

We give an averaging proof of the integral criterion used in \cite[proof of Theorem~19]{AE}. It will also allow us to recover the full criterion from divisibility in Section~\ref{sec:polynomial}.

\begin{lemma}\label{lem:nontrivial}
The space $\Qsp$ is nontrivial if and only if
\begin{equation}\label{eq:S}
 S_{\nu,m}:=\sup_{\phi\in G}\int_\Omega A_m(\phi z)h(z)^\nu\,d\mu(z)
 <\infty .
\end{equation}
\end{lemma}
\begin{proof}
If \eqref{eq:S} holds, every element of an orthonormal basis of $\Pol_m$ belongs to $\Qsp$ by \eqref{eq:mixed}. Each such element has positive energy at $0$. Conversely, take $f\in\Qsp$ outside its seminorm kernel. There is $\psi\in G$ for which $u=f\circ\psi$ satisfies $P_m u\ne0$. Apply \eqref{eq:schur} to $L=P_m\pi(\phi_w)$ and input $u$ to get
\[
 \int_K E_m(\pi(k)u)(w)\,dk
 \ge \frac{A_m(w)}{d_m}\|P_m u\|_F^2 .
\]
Set $w=\phi z$ and integrate against $h(z)^\nu\,d\mu(z)$. By Tonelli's theorem the resulting left side is an average of integrals for the translates $u\circ k^{-1}\circ\phi$. Each is bounded by $[f]_{\nu,m}^2$. Consequently
\[
 S_{\nu,m}\le \frac{d_m}{\|P_m u\|_F^2}[f]_{\nu,m}^2 .
\]
\end{proof}

We also recall the elementary integral comparison of \cite[Proposition~5]{AE}. For $\beta\ge0$,
\begin{equation}\label{eq:holder}
 \sup_{\phi\in G}\int_\Omega h(\phi z)^\beta h(z)^\nu\,d\mu(z)<\infty
 \quad\Longleftrightarrow\quad
 \nu\ge0\ \text{ and }\ \beta+\nu>p-1 .
\end{equation}
The identity automorphism gives the necessary condition on the sum by \eqref{eq:polar}. For $\beta,\nu\ge0$ satisfying that condition, H\"older's inequality with weights $\beta/(\beta+\nu)$ and $\nu/(\beta+\nu)$ bounds the integral by $\int_\Omega h^{\beta+\nu}\,d\mu$. If either exponent is zero this follows directly from invariance.

To exclude $\nu<0$, one can more generally replace $h^\beta$ by any nonnegative continuous function $A$ with $A(0)>0$. Take $\phi=\phi_x$ and change variables to $w=\phi_x z$. Since $h(0,x)=1$ and $h$ is a polynomial in $w$ and $\bar x$, we can choose a closed ball $U$ of positive radius about $0$ inside $\Omega$ such that $A$ is bounded below by a positive constant on $U$ and $|h(w,x)|\ge 1/2$ for $w\in U$, $x\in\Omega$. Then \eqref{eq:generic-transform} gives $h(\phi_x w)\le 4h(x)$ on $U$. The integral over $U$ is at least a positive constant times $h(x)^\nu$, which tends to infinity as $x$ approaches the boundary. In particular, \eqref{eq:S} fails for all $m$ when $\nu<0$.

\begin{corollary}\label{cor:ball}
On the unit ball $\B_d$ of complex dimension $d>1$, every nonzero signature $m$ satisfies $\mathcal R_m=[0,1]$. For every $\nu\in\R$, $\Qsp=Q_{\nu,\one}$ with equivalent seminorms, where $\one$ is the signature of degree one. These spaces contain nonconstant functions exactly when $\nu>d-1$.
\end{corollary}
\begin{proof}
Here $r=1$, $p=d+1$, $h(z)=1-\|z\|^2$, and all nonzero signatures have height one. By \eqref{eq:phi}, $A_{\one}(z)$ is the squared Hilbert--Schmidt norm of $B(z,z)^{1/2}$. This operator has eigenvalue $h(z)$ in the radial direction and $h(z)^{1/2}$ in each of the $d-1$ transverse directions. Thus
\[
 A_{\one}(z)=(d-1)h(z)+h(z)^2\asymp h(z).
\]
Both bounds are uniform, and $h(z)$ tends to zero at the boundary. Hence $\mathcal R_{\one}=[0,1]$. Lemma~\ref{lem:nontrivial} and \eqref{eq:holder} with $\beta=1$ give the threshold. At $\nu=d-1$ the identity translate already gives logarithmic divergence, since the radial integrand is comparable to $(1-t)^{-1}$ near $1$. The common null space is $\mathcal M_0=\C$. Both assertions of Theorem~\ref{thm:comparison} now apply.
\end{proof}

For $\nu=d\alpha$ with $\alpha>0$, the first-order functional in \eqref{eq:qnorm} is the supremum of the power-weighted integrals $J_\alpha(f,a)$ of Ouyang, Yang and Zhao \cite[Propositions~3.4 and~3.6]{OYZ}, with the same volume normalization. Indeed, after changing variables by the automorphism, the energy is the squared invariant gradient and the weight becomes $h(\phi_a z)^{d\alpha}$. Their Green function has a pole of order $2d-2$ in the radial coordinate about $a$. Its $\alpha$-th power is locally integrable there precisely when
\[
 \int_0^\varepsilon t^{2d-1-(2d-2)\alpha}\,dt<\infty,
 \qquad\text{that is,}\qquad \alpha<\frac{d}{d-1}.
\]
At a point where the derivative of $f$ is nonzero, the invariant gradient is bounded away from zero on a neighborhood of the pole. This accounts for the upper cutoff in \cite[Theorem~3.8]{OYZ}. The power weight in Corollary~\ref{cor:ball} has no such restriction.

On $\D$ the same comparison gives $Q_{\nu,k}=Q_{\nu,1}$ for all integers $k\ge1$. For $0\le\nu\le1$ this also follows from the weighted action theorem of \Eng{} \cite{E19}. To make the identification explicit, $K_k(z,w)=(z\bar w)^k/k!$, so that
\[
 E_k(f)(x)=\frac{1}{k!}\left|(f\circ\phi_x)^{(k)}(0)\right|^2 .
\]
Use the spaces $\widetilde Q^{(\lambda)}_{k,\rho}$ of \cite[Example~3]{E19} with $\lambda=0$ and $\rho=\nu$. With the same area normalization their squared seminorm is $k![f]_{\nu,k}^2$, so the seminorms differ by the factor $\sqrt{k!}$. The second case of \cite[Proposition~27]{E19} identifies all these spaces, for $\nu>-1$ and $k\ge1$, with the same coefficient space. Explicitly, if $a_j(u)$ denotes the $j$-th Taylor coefficient of $u$ at $0$, its squared seminorm is equivalent to
\[
 \sup_{\phi\in\Aut(\D)}
 \sum_{j\ge1}(j+1)^{1-\nu}|a_j(f\circ\phi)|^2 .
\]
The constant coefficient has weight zero. This includes both endpoints of the disc question.

\section{Polynomiality and boundary orders}\label{sec:polynomial}

The radial part of an invariant differential operator can be studied through the differential-reflection operators of a root system. For the radial part isomorphism see Narayanan and Pasquale \cite[Corollary~2.6]{NP} at the trivial line bundle parameter. Zhang \cite[Section~4, Lemma~4.1 of the preprint]{Zhang} describes the action of conjugated Cherednik operators on monomials in hyperbolic tangent coordinates. We give a direct argument in the bounded realization. The joint Peirce spaces account for the cancellation of all square roots, and the Taylor degrees give both ends of the range.

\begin{theorem}\label{thm:poly}
For any pair of signatures $m,n$ there is a symmetric real polynomial $R_{mn}$ in $r$ variables such that, for every $k\in K$ and every $t\in(-1,1)^r$,
\begin{equation}\label{eq:poly}
 A_{mn}\Big(k\sum_{j=1}^r t_j e_j\Big)
   =R_{mn}(t_1^2,\ldots,t_r^2).
\end{equation}
This includes zero and repeated spectral coordinates. Every nonzero homogeneous part of $R_{mn}$ has degree between $\big||m|-|n|\big|$ and $|m|+|n|$, inclusive.
\end{theorem}
\begin{proof}
Write $M=|m|$, $N=|n|$ and $x=\sum t_j e_j$. Introduce independent real variables $u_1,\ldots,u_r$, set $u_0=1$, and define
\[
 S(u)|_{Z_{il}}=u_i u_l I,\qquad
 \Phi_{t,u}(z)=x-S(u)\sum_{j=0}^{M-1}D(z,x)^j z .
\]
The sum is empty if $M=0$. By \eqref{eq:peirce} and \eqref{eq:phi}, at $u_j=\sqrt{1-t_j^2}$ the Taylor polynomials of $\Phi_{t,u}$ and $\phi_x$ through degree $M$ agree. For an orthonormal basis $(w_\alpha)$ of $\Pol_n$ form the real polynomial
\[
 B_{mn}(t,u)=\sum_\alpha\|P_m(w_\alpha\circ\Phi_{t,u})\|_F^2 .
\]
At the indicated values of $u_j$, this is $A_{mn}(x)$. For independent $u_j$ the composition makes sense because the $w_\alpha$ are polynomials on all of $Z$.

Fix $j$ and put $k_j=\exp(2\pi i D_j)$. This element of $K$ fixes $x$ and acts on $Z_{il}$ by $(-1)^{\delta_{ji}+\delta_{jl}}$. Consequently, changing the sign of $u_j$ alone replaces $\Phi_{t,u}$ by $k_j\circ\Phi_{t,u}$. Since $(w_\alpha\circ k_j)$ is another orthonormal basis of $\Pol_n$, this change leaves $B_{mn}$ invariant. It follows that $B_{mn}$ is even in every $u_j$. We can now replace $u_j^2$ by $1-t_j^2$ to obtain a polynomial in $t$. By $K$-invariance this polynomial is invariant under permutations and independent sign changes of the $t_j$. Indeed, $K$ acts transitively on ordered frames, and $\exp(i\pi D_j)$ changes the sign of $e_j$ while fixing the other frame vectors. The identities hold on the open cube of signed spectral values and hence as polynomial identities. This proves \eqref{eq:poly}.

For the degree assertion, consider a monomial contributing to the degree $M$ part in $z$ of $w_\alpha(\Phi_{t,u}(z))$. Among the $N$ factors, let $\ell$ come from the nonconstant part of $\Phi_{t,u}$. A factor of $z$-degree $j$ has $t$-degree $j-1$ and $u$-degree at most two. The remaining $N-\ell$ factors each contribute one $t$. Thus the $t$-degree is $M+N-2\ell\ge |M-N|$, and the joint degree in $(t,u)$ is at most $M+N$. Projection preserves these bounds. Taking squares doubles them, and replacing the even powers of $u_j$ by powers of $1-t_j^2$ preserves the lower bound on $t$-degree and the upper bound on total degree. Passing to the variables $t_j^2$ gives the assertion.
\end{proof}

Following \cite[Section~5]{AE}, write
\[
 \Delta_k\Delta_m=\sum_j q^j_{km}\Delta_j .
\]
These structure constants are distinct from the height function $q$. For completeness, one can recover the product on arbitrary smooth inputs from its action on the polynomial kernels. At $0$ the operator $\Delta_k\Delta_m$ depends only on the Taylor polynomial of real degree at most $2(|k|+|m|)$. Average this polynomial over $K$. Invariance preserves the value of the operator at $0$. Scalar rotations leave only terms of bidegree $(l,l)$, and Schur's lemma makes each invariant term a linear combination of the $K_j$ with $|j|=l$. Since $(\Delta_j K_n)(0)=\delta_{jn}d_n$, the coefficient of $K_j$ in the averaged Taylor polynomial of $U$ is $(\Delta_j U)(0)/d_j$ for $|j|\le |k|+|m|$. Indeed, $\phi_0=-I$ and $\Delta_j$ at $0$ uses only the term of bidegree $(|j|,|j|)$. Applying the product to this average gives
\[
 q^j_{km}=\frac{(\Delta_k\Delta_m K_j)(0)}{d_j},
 \qquad q^j_{km}=0\quad\text{if } |j|>|k|+|m|.
\]
The vanishing follows from homogeneity. Covariance transports the identity at $0$ to every point of $\Omega$. This is the part of the basis theorem of \cite[Proposition~2]{AE} needed here.

\begin{corollary}\label{cor:finite}
The expansion of \cite[Theorem~26]{AE} is finite. More precisely,
\begin{equation}\label{eq:finite}
 \Delta_m K_n
 =\sum_{\big||m|-|n|\big|\le |k|\le |m|+|n|}
           \frac{d_n}{d_k}\,q^n_{km}K_k ,
\end{equation}
and $q^n_{km}=0$ outside the displayed range.
\end{corollary}
\begin{proof}
For each $l\ge0$, the restrictions of the $K_k$ with $|k|=l$ to $\sum_i t_i e_i$ are symmetric homogeneous polynomials of degree $l$ in $y_i=t_i^2$. This follows from $K$-invariance and homogeneity, or from Theorem~\ref{thm:poly} with $m=0$. These restrictions are linearly independent. Indeed, a relation on the spectral section holds throughout $\Omega$ by $K$-invariance, and applying each $\Delta_j$ at $0$ separates the coefficients. The signatures of degree $l$ are the partitions of $l$ into at most $r$ parts, so their number is the dimension of the space of symmetric homogeneous polynomials of degree $l$ in $r$ variables.

Expand each homogeneous part of $R_{mn}$ in this basis and use \eqref{eq:poly} to lift the resulting finite sum to $\Omega$. Theorem~\ref{thm:poly} gives the stated range of degrees. With the coefficient $c_k$ understood to be zero outside this range, we obtain
\[
 d_k c_k=(\Delta_k A_{mn})(0)=(\Delta_k\Delta_m K_n)(0)=d_n q^n_{km}.
\]
This proves both claims.
\end{proof}

\begin{theorem}\label{thm:order}
For every signature $m$, the set $\mathcal R_m$ is a closed interval $[0,\rho_m]$ with
\[
 \rho_m\in\Z_{\ge0},\qquad r\rho_m\le 2|m|.
\]
In fact, $\rho_m$ is the multiplicity of each factor $1-y_j$ in $R_{mm}(y_1,\ldots,y_r)$. Moreover,
\begin{equation}\label{eq:threshold}
 \Qsp\text{ is nontrivial}
 \quad\Longleftrightarrow\quad
 \nu\ge0\ \text{ and }\ \nu+\rho_m>p-1 .
\end{equation}
\end{theorem}
\begin{proof}
Write $R=R_{mm}$. This is a nonzero polynomial since $R(0)=d_m$. By symmetry all the factors $1-y_i$ have the same multiplicity, say $b_m$. Hence
\begin{equation}\label{eq:face}
 R(y)=\prod_{i=1}^r(1-y_i)^{b_m} S_m(y),
 \qquad S_m(1,y_2,\ldots,y_r)\not\equiv0 .
\end{equation}
The polynomial $S_m$ is nonnegative on the closed cube $[0,1]^r$ by continuity from its interior. It is bounded there, so $A_m\le C h^{b_m}$ throughout $\Omega$. Choose a point on the face $y_1=1$ with $S_m>0$ and with the other coordinates distinct and in $(0,1)$. Such points exist since a nonzero polynomial cannot vanish on an open subset of the face. For $r=1$ use $S_m(1)>0$. Approaching this point from the interior rules out every exponent larger than $b_m$. Thus $\rho_m=b_m$, and the degree bound follows from \eqref{eq:face} and Theorem~\ref{thm:poly}.

The upper bound for $A_m$ and \eqref{eq:holder} give sufficiency in \eqref{eq:threshold} by Lemma~\ref{lem:nontrivial}. The negative parameters have already been excluded. For necessity take $\phi$ to be the identity in \eqref{eq:S}. In a sufficiently small box next to the selected face point we have $A_m\ge c h^{b_m}$ and all the factors $|t_i^2-t_j^2|$ and $t_i$ are bounded below by positive constants. The same holds for $1-t_j^2$ when $j>1$. Formula~\eqref{eq:polar} bounds the integral from below by a positive multiple of
\[
 \int_{1-\delta}^1 (1-t_1^2)^{\nu-p+b_m}\,dt_1 .
\]
This integral is infinite when $\nu+b_m\le p-1$, including equality.
\end{proof}

The equivalence \eqref{eq:threshold} is the criterion of \cite[Theorem~19]{AE}. Formula~\eqref{eq:face} gives an alternative proof of the criterion and sharpens the half-integrality conclusion there to integrality. It also shows why an estimate along a single approach to the boundary suffices to prove optimality once a global upper bound has been established.

\section{The last part of a signature and exact decay}\label{sec:tube}

The last position in a signature is eligible precisely when $r\mid d$. Indeed, \eqref{eq:parameters} gives
\begin{equation}\label{eq:tube}
 \frac dr=1+b+\frac a2(r-1),\qquad p=\frac{2d}{r}-b .
\end{equation}
Even when the position is eligible, it can contribute to the height only at maximal height. These two observations lead to the following classification.

\begin{theorem}\label{thm:tube}
Let $\Omega$ be an irreducible bounded symmetric domain of complex dimension $d$, rank $r$ and genus $p$. Write $q$ for the maximum height.
\begin{enumerate}
\item If $q(m)<q$ or $r\nmid d$, then $\mathcal R_m=\{0\}$. In either case $\Qsp$ is nontrivial exactly when $\nu>p-1$. For $\nu\le p-1$ one has $\Qsp=\mathcal M_{q(m)-1}$.
\item If $\Omega$ is of tube type, then for every signature $m$,
\begin{equation}\label{eq:dichotomy}
 \rho_m=
 \begin{cases}
 p,& r\mid d\ \text{and}\ q(m)=q,\\
 0,& \text{otherwise}.
 \end{cases}
\end{equation}
In particular, for $\nu\le p-1$ the space $\Qsp$ is nontrivial exactly when $r\mid d$, $q(m)=q$ and $\nu\ge0$.
\end{enumerate}
\end{theorem}

We first establish a pointwise lower bound valid on every irreducible domain. For $1\le j\le r$, put $c_j=e_1+\cdots+e_j$ and let $W_j$ be the Peirce $1$-space of $c_j$, the eigenspace of $D(c_j,c_j)$ for the eigenvalue $1$. Let $N_j$ be the Jordan determinant on $W_j$ composed with the orthogonal projection onto $W_j$, normalized by $N_j(c_j)=1$. With $m_{r+1}=0$, the generalized power
\begin{equation}\label{eq:powers}
 v_m=\prod_{j=1}^r N_j^{m_j-m_{j+1}}
 \quad\text{belongs to }\Pol_m .
\end{equation}
See \cite[pp.~69--70, Theorem~2.1]{FK} and \cite[Section~2 and Proposition~3.1]{CalSurvey}. In particular $v_m(\sum_j z_j e_j)=\prod_j z_j^{m_j}$.

\begin{lemma}\label{lem:lower}
If $m_r=0$, then $A_m(t e_r)\ge1$ for $|t|<1$, $t\in\R$. Consequently $\mathcal R_m=\{0\}$.
\end{lemma}
\begin{proof}
For $m=0$ this follows from $A_0=1$. Otherwise set $x=t e_r$, $W=\ker D_r$ and $v=v_m/\|v_m\|_F$. For $j<r$, the joint Peirce decomposition gives $W_j\subset W$. Since the last factor in \eqref{eq:powers} has exponent zero, $v$ depends only on the orthogonal projection onto $W$.

For $z\in W$, \eqref{eq:peirce} gives $B(x,x)^{1/2}z=z$. Also $\{z,e_r,z\}=0$. Indeed, applying the triple derivation $iD_r$ to this vector gives $-i\{z,e_r,z\}$, and $-1$ is outside the spectrum of $D_r$. Hence $D(z,x)z=0$, and \eqref{eq:phi} gives $\phi_x(z)=x-z$ on $W\cap\Omega$. As $x\perp W$,
\[
 (v\circ\phi_x)|_{W\cap\Omega}=(-1)^{|m|}v|_{W\cap\Omega}.
\]
In coordinates adapted to $W\oplus W^\perp$, every monomial involving a coordinate of $W^\perp$ is Fischer orthogonal to $v$. Thus the degree $|m|$ term of this restriction determines the pairing, and
\[
 \big|\ip{P_m(v\circ\phi_x)}{v}_F\big|=1 .
\]
Include $v$ in a Fischer orthonormal basis of $\Pol_m$. Equations \eqref{eq:energy} and \eqref{eq:mixed} yield $A_m(x)\ge1$. Since $A_m$ is bounded and $h(x)=1-t^2$, only the exponent zero is admissible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tube}(i)]
Put $m^-=(m_1,\ldots,m_{r-1},0)$. If the last position contributes to \eqref{eq:height}, then $a(r-1)$ is even and $m_r>a(r-1)/2$. For every eligible $j$ we have
\[
 m_j\ge m_r>\tfrac a2(r-1)\ge\tfrac a2(j-1).
\]
It follows that $q(m)=q$ and, by \eqref{eq:tube}, $r\mid d$. Under either hypothesis of part~(i), the last position therefore contributes nothing. All other positions are unchanged, so $q(m^-)=q(m)$. By Theorem~\ref{thm:comparison}(ii) and Lemma~\ref{lem:lower},
\[
 \mathcal R_m=\mathcal R_{m^-}=\{0\}.
\]
Theorem~\ref{thm:order} gives the nontriviality criterion. At every other weight the space coincides with its seminorm kernel.
\end{proof}

The passage to $m^-$ is essential. A signature below maximal height may have all its parts positive, as $(1,1)$ does on the two matrix balls considered below.

We now assume that $\Omega$ is of tube type and $r\mid d$. Put $s=d/r$ and $\tau=(s,\ldots,s)$. Since $b=0$, \eqref{eq:tube} gives $s=1+a(r-1)/2$ and $p=2s$. In this case $W_r=Z$ and $N=N_r$ is the Jordan determinant on $Z$. The component $\Pol_\tau$ is the line $\C N^s$. Its role in the highest quotient also appears in Arazy's work on generalized Hankel operators \cite{Arazy}. The following kernel identity is the determinant calculation of \cite[Example~9 and Section~5]{AE}. We give a proof that also explains the projection used in the rectangular matrix example.

\begin{lemma}\label{lem:top}
On a tube type domain with $r\mid d$, $A_\tau(x)=h(x)^p$ for all $x\in\Omega$.
\end{lemma}
\begin{proof}
Since the last position is eligible, a signature $m$ of maximal height satisfies $m_r\ge s$. Thus $|m|\ge rs=d$. The signature $\tau$ has maximal height and attains this minimum degree. Let $v=N^s/\|N^s\|_F$. For fixed $x$, the polynomial $w\mapsto v(w)-v(w-x)$ has degree less than $d$ and hence belongs to $\mathcal M_{q-1}$. Invariance of this subspace gives the first equality in
\begin{align}
 P_\tau(v\circ\phi_x)
 &=P_\tau\big(v(\phi_x(\cdot)-x)\big) \notag\\
 &=(-1)^d P_\tau\big(v(B(x,x)^{1/2}\,\cdot)\big).
 \label{eq:topjet}
\end{align}
For the second equality, only the linear term of $\phi_x(z)-x$ contributes in degree $d$.

By $K$-invariance we may take $x=\sum_j t_j e_j$. For real $\theta$, $v(\exp(i\theta D_j)z)$ is a scalar multiple of $v(z)$. Evaluation at $\sum_j e_j$ gives the scalar $e^{is\theta}$. Analytic continuation in $\theta$ gives $v(\exp(uD_j)z)=e^{su}v(z)$ for real $u$. The joint Peirce decomposition yields
\[
 B(x,x)^{1/2}=\prod_{j=1}^r\exp\big(\log(1-t_j^2)D_j\big),
 \qquad v(B(x,x)^{1/2}z)=h(x)^s v(z).
\]
By \eqref{eq:topjet} the projected vector is $(-1)^dh(x)^s v$. Taking its squared norm gives $A_\tau(x)=h(x)^{2s}=h(x)^p$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tube}(ii)]
Part~(i) leaves only $r\mid d$ and $q(m)=q$. In this case $q(m)=q(\tau)$, so Theorem~\ref{thm:comparison}(ii) and Lemma~\ref{lem:top} give $\mathcal R_m=\mathcal R_\tau=[0,p]$. The endpoint is exact since $h(te_r)\to0$ as $t\uparrow1$. Theorem~\ref{thm:order} now gives the assertion for $\nu\le p-1$.
\end{proof}

For the exceptional tube type domain of rank three one has $d=27$, $a=8$ and $s=9$. Representatives of the four heights are $0$, $(9,0,0)$, $(9,9,0)$ and $(9,9,9)$. Their exponents are $0,0,0,18$, respectively.

The matrix balls $I_{2,2}$ and $I_{2,3}$ have the same height function and both have integral dimension-to-rank ratio. Their maximal-height exponents differ. The table in \cite[Section~5]{AE} records the orders for several signatures, including $(2,2)$. We compute the two kernels for this signature and deduce the orders for all signatures.

\begin{proposition}[Two matrix balls]\label{prop:matrices}
Let $\Omega_{2,k}=I_{2,k}$ be the open operator norm ball of complex $2$-by-$k$ matrices, $k=2,3$. At a real diagonal point with singular values $t_1,t_2$ put $U=1-t_1^2$, $V=1-t_2^2$. Then
\[
 A_{(2,2)}=
 \begin{cases}
 (UV)^4,& k=2,\\
 (UV)^2\big((UV)^2+U^2+V^2+U^2V+UV^2+UV\big),& k=3 .
 \end{cases}
\]
For an arbitrary signature $m=(m_1,m_2)$, the decay exponent and the set of weights for which $\Qsp$ is nontrivial are as follows.
\[
\begin{array}{c|c|c|c}
 \text{Domain}&\text{Condition}&\rho_m&\{\nu:Q_{\nu,m}\text{ is nontrivial}\}\\ \hline
 I_{2,2}&m_2<2&0&(3,\infty)\\
 I_{2,2}&m_2\ge2&4&[0,\infty)\\
 I_{2,3}&m_2<2&0&(4,\infty)\\
 I_{2,3}&m_2\ge2&2&(2,\infty)
\end{array}
\]
\end{proposition}

\begin{proof}
Both balls have rank two and $a=2$. Their genera are $4$ and $5$, respectively. By \eqref{eq:height}, a signature has height two precisely when $m_2\ge2$. For $k=2$, Lemma~\ref{lem:top} applies with $s=2$.

Consider $k=3$, where $b=1$. Every polynomial of degree less than four belongs to $\mathcal M_1$. The degree bound and invariance of $\mathcal M_1$ allow the same subtraction as in \eqref{eq:topjet}. Taking the degree-four term then gives, for every $w\in\Pol_{(2,2)}$,
\[
 P_{(2,2)}(w\circ\phi_x)=P_{(2,2)}\big(w(B(x,x)^{1/2}\,\cdot)\big).
\]
Let $L_{12},L_{13},L_{23}$ be the maximal minors. We claim that the six products of two such minors, with repetition, form an orthogonal basis of $\Pol_{(2,2)}$.

First, the orbit of $L_{12}^2$ under $K$ spans this component by \eqref{eq:powers} and irreducibility. Column permutations give all three squares. Rotating two columns while fixing the third gives squares of normalized sums or differences of any two minors. After rescaling and subtracting the individual squares, we obtain all three cross products.

For the reverse inclusion, every element of $K$ preserves matrices of rank at most one. Indeed, the triple product on this ball satisfies $\{Z,W,Z\}=ZW^*Z$. The condition $ZW^*Z\in\C Z$ for all $W$ is therefore invariant under $K$, whose elements preserve the triple product. This condition is equivalent to $\operatorname{rank}Z\le1$. A rank-one factorization proves one direction. Conversely, for a nonzero entry of $Z$ choose $W$ to be the corresponding matrix unit. Then $ZW^*Z$ is a nonzero outer product. It follows that each translate of $L_{12}$ is a homogeneous quadratic vanishing on matrices of rank at most one. Such a quadratic has no pure term in either row. Its bilinear part is alternating because it vanishes when the two rows coincide. Hence it is a linear combination of the three minors. Squaring proves the reverse inclusion. The six products have distinct weights under the column torus, so they are pairwise orthogonal.

At the given point the positive square root of the Bergman operator acts by
\[
 z\longmapsto
 \operatorname{diag}(\sqrt U,\sqrt V)\,z\,
 \operatorname{diag}(\sqrt U,\sqrt V,1).
\]
The three minors are eigenvectors for composition with this map, with eigenvalues $UV$, $U\sqrt V$ and $V\sqrt U$. Each of the six products thus remains in $\Pol_{(2,2)}$ after composition. Summing the squared eigenvalues on the normalized products gives the displayed formula for $A_{(2,2)}$. The parenthesis is bounded on the spectral square and tends to $V^2>0$ as $U\downarrow0$ with $V$ fixed in $(0,1)$. Since $h(x)=UV$, the exact exponent is two.

Theorem~\ref{thm:tube}(i) gives the two rows with $m_2<2$. For $m_2\ge2$, Theorem~\ref{thm:comparison}(ii) transfers the entire set of admissible exponents from $(2,2)$. Applying Theorem~\ref{thm:order} gives the stated weight intervals. The transfer concerns the exponents. The two displayed kernel formulas are specific to the signature $(2,2)$.
\end{proof}

\section{Conclusion}

On every irreducible bounded symmetric domain, signatures of equal height give equivalent integral seminorms on the same finite domain and admit exactly the same boundary powers. These two statements contain different information. When $\rho_m>p-1$, the nontriviality interval is always $[0,\infty)$ and cannot determine the exponent. This occurs at maximal height on a tube type domain with $r\mid d$. There the double average in \eqref{eq:double} transfers the exact exponent from the determinant representation. On $I_{2,3}$, by contrast, the interval $(2,\infty)$ determines the maximal-height exponent $2$ because the genus is $5$.

The last part of a signature explains the scope of the vanishing result. Below maximal height it can always be set to zero without changing the height. If $r\nmid d$, this remains true even at maximal height. In both cases the resulting kernel stays bounded below along a spectral ray, and the original exponent is zero.

In the numbering of Arazy and \Eng{} \cite[Section~5]{AE}, Theorem~\ref{thm:comparison} proves Conjecture~24 and Corollary~\ref{cor:ball} proves Conjecture~22. Under the divisibility assumption of Conjecture~23, Theorem~\ref{thm:tube}(ii) proves both of its assertions. Part~(i) supplies the nonintegral case and the lower-height assertion beyond tube type. The diagonal case of Theorem~\ref{thm:poly} proves Conjecture~25. Corollary~\ref{cor:finite} gives the finite expansion for mixed kernels, and Theorem~\ref{thm:order} identifies the decay exponent with a polynomial factor multiplicity. The disc statement in Conjecture~21 follows from the earlier result of \Eng{} \cite{E19} and is recovered here by the general comparison.

\section*{Declarations}

\textbf{Data and code availability.} This work uses no external datasets. The authors formalized the main results in Lean~4 using Mathlib. The source code for this version of the paper is available at \url{https://github.com/renhu9120/q-spaces-bounded-symmetric-domains/tree/v1.0.0}. The accompanying \href{https://github.com/renhu9120/q-spaces-bounded-symmetric-domains/blob/v1.0.0/docs/verification.md}{verification guide} gives instructions for checking the proofs and maps the results in the paper to their Lean declarations.

\textbf{Use of generative AI.} The authors used OpenAI tools, including Codex, to search the literature, check mathematical arguments, and Lean formalization. The authors take full responsibility for the mathematical arguments, the formalization, and the final text.


\begin{thebibliography}{99}

\bibitem{Arazy} J.~Arazy, \emph{Boundedness and compactness of generalized Hankel operators on bounded symmetric domains}, J. Funct. Anal. \textbf{137} (1996), 97--151. \doi{10.1006/jfan.1996.0042}.

\bibitem{AE} J.~Arazy and M.~\Eng, \emph{$Q_p$-spaces on bounded symmetric domains}, J. Funct. Spaces Appl. \textbf{6} (2008), no.~3, 205--240. \doi{10.1155/2008/342050}.

\bibitem{CalSiegel} M.~Calzi, \emph{Invariant spaces of holomorphic functions on symmetric Siegel domains}, J. Operator Theory \textbf{94} (2025), no.~2, 559--611. \doi{10.7900/jot.2024feb23.2454}. Preprint \href{https://arxiv.org/abs/2211.06058}{arXiv:2211.06058}.

\bibitem{CalSurvey} M.~Calzi, \emph{A survey on invariant spaces of holomorphic functions on symmetric domains}, in \emph{New Trends in Complex Analysis, Fourier Analysis, and Operator Theory}, Springer INdAM Series, vol.~66, Springer, Singapore, 2026, 55--103. \doi{10.1007/978-981-95-5280-1_3}.

\bibitem{E19} M.~\Eng, \emph{$Q_p$ spaces for weighted M\"obius actions}, J. Math. Anal. Appl. \textbf{477} (2019), 1434--1462. \doi{10.1016/j.jmaa.2019.05.023}. \href{https://users.math.cas.cz/~englis/101.pdf}{Author's manuscript}.

\bibitem{FK} J.~Faraut and A.~Kor\'anyi, \emph{Function spaces and reproducing kernels on bounded symmetric domains}, J. Funct. Anal. \textbf{88} (1990), 64--89. \doi{10.1016/0022-1236(90)90119-6}.

\bibitem{NP} E.~K.~Narayanan and A.~Pasquale, \emph{Differential operators, radial parts and a one-parameter family of hypergeometric functions of type BC}, \href{https://arxiv.org/abs/1705.00277}{arXiv:1705.00277} (2017).

\bibitem{OYZ} C.~Ouyang, W.~Yang and R.~Zhao, \emph{M\"obius invariant $Q_p$ spaces associated with the Green's function on the unit ball of $\C^n$}, Pacific J. Math. \textbf{182} (1998), no.~1, 69--99. \doi{10.2140/pjm.1998.182.69}.

\bibitem{Zhang} G.~Zhang, \emph{Spherical transform and Jacobi polynomials on root systems of type BC}, Int. Math. Res. Not. (2005), no.~51, 3169--3189. \doi{10.1155/IMRN.2005.3169}. Preprint \href{https://arxiv.org/abs/math/0503735}{arXiv:math/0503735}.

\end{thebibliography}
\end{document}